\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\revA}{cb7dda3eb28125e4c664e8cdf8c3f0c325a82f027357a2203d32ae1be619b19a}
\newcommand{\revB}{995f3c89628f05e71650cb8597e88d73424bb3ff8018d7d3aa0c5ee78ee14d82}

\newcommand{\N}{\mathbb N}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\rg}[1]{[#1]}
\newcommand{\Fam}{\mathcal F}
\newcommand{\cl}[1]{\lceil#1\rceil}
\newcommand{\fl}[1]{\lfloor#1\rfloor}

\title{Interval partitions of the sets meeting a set or each of disjoint blocks, and an exact threshold}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Interval partitions of the sets meeting disjoint blocks}

\hypersetup{
  pdftitle={Interval partitions of the sets meeting a set or each of disjoint blocks, and an exact threshold},
  pdfauthor={Yifeng Li},
  pdfsubject={For pairwise disjoint finite sets A\_0, ..., A\_\{k-1\} and B, let F be the family of the subsets of their union that meet B or meet every A\_i. For B empty and the b blocks {i} x [n] of [b] x [n] with n >= 1, F can be partitioned into intervals [L,U] with |U| >= d exactly when 2d <= b(n+1). In general F has partitions with |U| at least the ceiling of (|A\_0|+...+|A\_\{k-1\}|+|B|)/2 and at least the sum of the ceilings of |A\_i|/2 plus max(ceiling(|B|/2)-1,0). For two blocks and n points in all, a parity condition gives |U| >= floor(n/2)+1 and a count of three-element sets excludes floor(n/2)+2. All statements are proved in Lean 4.},
  pdfkeywords={interval partitions, Boolean lattice, Stanley depth, squarefree monomial ideals, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For pairwise disjoint finite sets $A_0,\dots,A_{k-1}$ and $B$, let $\Fam$ be the family of the
subsets of their union that meet $B$ or meet every $A_i$. For $B=\emptyset$ and the $b$ blocks
$\{i\}\times\rg n$ of $\rg b\times\rg n$ with $n\ge1$, $\Fam$ can be partitioned into intervals $[L,U]$ with $\card U\ge d$ exactly when
$2d\le b(n+1)$. In general $\Fam$ has partitions with $\card U\ge\cl{(\sum_i\card{A_i}+\card B)/2}$
and with $\card U\ge\sum_i\cl{\card{A_i}/2}+\max(\cl{\card B/2}-1,0)$. For two blocks and $n$ points in all, a parity
condition gives $\card U\ge\fl{n/2}+1$ and a count of three-element sets excludes $\fl{n/2}+2$.
All statements are proved in Lean~4.
\end{abstract}


This note registers the theorem of batch \texttt{B0026} and the two theorems of batch
\texttt{B0097} of \cite{clarelab2026math}. They concern partitions into intervals of the family of
sets that meet a given set or each of given disjoint blocks. Each theorem below states exactly what
its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ we write $\rg n=\{j\in\N : j<n\}$. As in the Lean statements, the set $\alpha$ below
lies in the universe \texttt{Type} of Lean.

\emph{Interval partitions.} Let $N$ be a finite set and $\Fam$ a family of subsets of $N$. For
$L\subseteq U\subseteq N$ let $[L,U]=\{S : L\subseteq S\subseteq U\}$. For $q\in\N$, a
\emph{partition of $\Fam$ into intervals with upper ends of at least $q$ points} is a finite set $P$
of pairs $(L,U)$ of subsets of $N$ with $L\subseteq U$, $\card U\ge q$ and $[L,U]\subseteq\Fam$,
such that every $S\in\Fam$ lies in $[L,U]$ for exactly one $(L,U)\in P$. All families below are
closed under taking supersets within $N$, so the condition $[L,U]\subseteq\Fam$ says $L\in\Fam$.

\emph{The families.} Let $\alpha$ be a set, $k\in\N$, $A_0,\dots,A_{k-1}$ pairwise disjoint finite
subsets of $\alpha$ and $B$ a finite subset of $\alpha$ disjoint from each $A_i$. Let
$N=A_0\cup\dots\cup A_{k-1}\cup B$ and
\[
  \Fam(A,B)=\{S\subseteq N : S\cap B\ne\emptyset\ \text{or}\ S\cap A_i\ne\emptyset\ \text{for all}\ i<k\}.
\]

\begin{theorem}[Sets meeting each of $b$ blocks of $n$ points]\label{thm:blocks}
Let $n,b,d\in\N$ with $n\ge1$, and let $\Fam$ be the family of the subsets of $\rg b\times\rg n$
that meet every block $\{i\}\times\rg n$ with $i<b$. Then $\Fam$ has a partition into intervals
with upper ends of at least $d$ points if and only if $2d\le b(n+1)$.
\end{theorem}

\begin{theorem}[Two lower bounds]\label{thm:lower}
Let $\alpha$, $k$, $A_0,\dots,A_{k-1}$ and $B$ be as above. Then $\Fam(A,B)$ has a partition into
intervals with upper ends of at least
\[
  \Bigl\lceil\frac{\card{A_0}+\dots+\card{A_{k-1}}+\card B}{2}\Bigr\rceil
\]
points, and a partition into intervals with upper ends of at least
\[
  \Bigl\lceil\frac{\card{A_0}}2\Bigr\rceil+\dots+\Bigl\lceil\frac{\card{A_{k-1}}}2\Bigr\rceil
  +\max\Bigl(\Bigl\lceil\frac{\card B}2\Bigr\rceil-1,\,0\Bigr)
\]
points.
\end{theorem}

\begin{theorem}[Two blocks and a set]\label{thm:two}
Let $\alpha$ be a set, $A_0,A_1,B$ pairwise disjoint finite subsets of $\alpha$, and let
$a=\card{A_0}$, $b=\card{A_1}$, $m=\card B$, $n=a+b+m$ and $h=\fl{n/2}$. Let $\Fam$ be the family
$\Fam(A,B)$ for $k=2$, that is, the family of the sets $S\subseteq A_0\cup A_1\cup B$ that meet $B$
or meet both $A_0$ and $A_1$.
\begin{enumerate}
\item If $n$ is odd, or if $a\ne b$ and $\min(a,b)$ is odd, then $\Fam$ has a partition into
  intervals with upper ends of at least $h+1$ points.
\item If
  \[
    \binom n3+m\binom{h+1}2+h\Bigl(\binom a2+\binom b2\Bigr)
    <\binom a3+\binom b3+h\binom n2,
  \]
  then $\Fam$ has no partition into intervals with upper ends of at least $h+2$ points.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

The works below state their results for the Stanley depth of monomial ideals. As recalled in
\cite[Section~2, pp.~2--3]{IQHyper}, Herzog, Vl\u{a}doiu and Zheng showed that the Stanley depth
of a monomial ideal equals the largest value, over the partitions of its characteristic poset into
intervals, of the least count attached to an upper end; for the squarefree ideals below this poset consists
of the sets of variables that contain the support of a generator, and the count is $\card U$.

\emph{\Cref{thm:blocks}.} For $b=1$ the family consists of the nonempty subsets of $\rg n$.
Bir\'o, Howard, Keller, Trotter and Young give an interval partition of the nonempty subsets of
$\rg n$ in which every upper end has at least $n/2$ elements \cite[Theorem~1.1, p.~476]{BHKTY2010}
and prove that the maximal ideal of $K[x_1,\dots,x_n]$ has Stanley depth $\cl{n/2}$
\cite[Theorem~2.2, p.~477]{BHKTY2010}. Ishaq and Qureshi state that the intersection $I$ of $k$
monomial prime ideals with pairwise disjoint sets of generators whose sum is the maximal ideal of a
polynomial ring in $N$ variables has Stanley depth at most $(N+k)/2$
\cite[Theorem~2.6, p.~4]{IQHyper}, and that the edge ideal of the complete $k$-partite hypergraph
with $k$ parts of $d$ vertices has Stanley depth $(N+k)/2$ for odd $d$ and between $N/2$ and
$(N+k)/2$ for even $d$ \cite[Corollary~2.12, p.~6]{IQHyper}. For $k=b$ and $d=n$ the family of
\cref{thm:blocks} is the characteristic poset of this edge ideal. New is the case of even $n$ and
$b\ge2$.

\emph{\Cref{thm:lower}.} For $k=1$ and $B=\emptyset$ the first bound is that of
\cite[Theorem~1.1, p.~476]{BHKTY2010}. Ishaq states that the Stanley depth of an intersection
$I_1S\cap\dots\cap I_rS$ of monomial ideals $I_i$ in pairwise disjoint sets of variables is at
least the sum of the Stanley depths of the $I_i$ \cite[Corollary~1.8, p.~3]{IshaqValues}. The two
bounds for nonempty $B$ are new.

\emph{\Cref{thm:two}.} For $B=\emptyset$, so that $n=a+b$, and primary monomial ideals $Q,Q'$ with $\sqrt Q=(x_1,\dots,x_t)$ and
$\sqrt{Q'}=(x_{t+1},\dots,x_n)$, Ishaq states
that $Q\cap Q'$ has Stanley depth at most $(n+2)/2$ when $t\ge2$ and $n\ge4$ \cite[Theorem~2.8, p.~4]{IshaqUpper}, and for
irreducible $Q,Q'$ the values $\cl{n/2}$ for odd $n$ and $n/2+1$ for even $n$ and odd $t$
\cite[Corollaries~2.9 and~2.10, p.~6]{IshaqUpper}. B\u{a}l\u{a}nescu, Cimpoea\c{s} and Krattenthaler
attach to squarefree monomial ideals $I\subset J$ integers $\beta^q_k(J/I)$ formed from the numbers
of sets of each size in the poset of $J/I$ \cite[(2.1), p.~4]{BCKHilbert}, prove that the Hilbert
depth of $J/I$ is the largest $q$ with $\beta^q_k(J/I)\ge0$ for all $k\le q$
\cite[Theorem~2.4, p.~5]{BCKHilbert}, and that the Stanley depth is at most the Hilbert depth
\cite[Corollary~2.8, p.~6]{BCKHilbert}. New is part~(a) for nonempty $B$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directories \path{batches/B0026} and
\path{batches/B0097} of \cite{clarelab2026math}, at the commits at which the batches were last
changed: \href{https://github.com/clareLab/math/tree/\revA/batches/B0026}{\texttt{\revA}} for
\texttt{B0026} and \href{https://github.com/clareLab/math/tree/\revB/batches/B0097}{\texttt{\revB}}
for \texttt{B0097}. The file \path{batches/B0026/B0026/Statements/Main.lean} defines the sets
meeting every block as \texttt{B0026.Statements.Full}, partitions into intervals as
\texttt{B0026.Statements.Partitions} and the statement of \cref{thm:blocks} as the proposition
\texttt{B0026.Statements.IntervalDepth}. The file \path{batches/B0097/B0097/Statements/Main.lean}
defines the family $\Fam(A,B)$ through \texttt{B0097.Statements.Meets} and
\texttt{B0097.Statements.Ground}, partitions into intervals as
\texttt{B0097.Statements.Partitions}, and the statements of \cref{thm:lower,thm:two} as the
propositions \texttt{B0097.Statements.IntervalPartitionBounds} and
\texttt{B0097.Statements.TwoBlocksBounds}. The files \path{batches/B0026/B0026/Verify.lean} and
\path{batches/B0097/B0097/Verify.lean} prove them as the theorems \texttt{B0026.R0066},
\texttt{B0097.R0225} and \texttt{B0097.R0226} and print their axioms: each of the three depends on
the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Both batches are
built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}